\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{alltt}
\usepackage{graphicx}
\usepackage[title]{appendix}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Thomson problem for N = 10},pdfauthor={Peter Graham}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathcal{E}}
\title{The Thomson problem for N = 10}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{First published October 22, 2026; this version November 20, 2026 (v12)\\[2pt]
\small Zenodo archive (Lean development in \texttt{lean}, checkers in \texttt{checks}):
\url{https://doi.org/10.5281/zenodo.23552641}}
\begin{document}
\maketitle
\begin{abstract}
For ten distinct points on the unit sphere, we prove that the bicapped
square antiprism uniquely minimizes Coulomb energy, up to orthogonal
transformations and relabeling.
We build on the Lean proof directed by Aravind Karthigeyan of the
tricapped trigonal prism's nine-point optimality and uniqueness.
We use the three-point positivity method of Bachoc and Vallentin and of
Cohn and Woo. A three-point semidefinite bound confines every competitor of
no greater energy to short intervals around the candidate's inner
products. Gram-determinant tests determine their assignment to pairs;
orthogonal alignment and a quantitative local energy inequality
then force congruence. The candidate's height is the unique critical point
in a rational interval. We formalize the argument in Lean.

This work has not yet been reviewed by experts.
The proofs, the Lean formalization, the certificate checkers and the text
were produced by AI models, working under the author's direction.
\end{abstract}

\section{Introduction}\label{sec:candidate}
For an injective map $x:\{0,\ldots,9\}\to S^2\subset\R^3$, put
\[
  \E(x)=\sum_{0\leq i<j\leq9}\frac1{\|x_i-x_j\|}.
\]
We call two configurations congruent when one is obtained from the other
by an element of $O(3)$ and a permutation of the ten indices; reflections
are allowed.

The candidate $p(h)$ is the bicapped square antiprism: two poles and two
squares at opposite heights, rotated by $\pi/4$
(Figure~\ref{fig:antiprism}); Section~\ref{app:candidate} gives its coordinates.
The energy of this family is $F(h)=\E(p(h))$, with the explicit expression
in~\eqref{eq:energy}. Write $S(h)=F'(h)$. Let $[a,b]$ be the exact
rational interval in Appendix~\ref{app:interval}, and define $h_*$ by
$S(h_*)=0$ and $h_*\in[a,b]$; numerically, $h_*\approx0.4226874$.

\begin{theorem}\label{thm:main}
The parameter $h_*$ exists and is unique in $[a,b]$. The configuration
$p=p(h_*)$ consists of ten distinct points on $S^2$. For every injective
$x:\{0,\ldots,9\}\to S^2$,
\[
 \E(p)\leq\E(x),\qquad
 \E(x)=\E(p)\quad\Longleftrightarrow\quad
 \exists Q\in O(3),\ \exists\sigma\in S_{10},\
 x_i=Qp_{\sigma(i)}\ \text{for all }i.
\]
\end{theorem}

Thomson wrote \emph{On the structure of the atom}~\cite[p.~237]{thomson}.
Our formalization reuses most of the nine-point Lean proof of optimality
and uniqueness directed by Karthigeyan~\cite{n9}.
New three-point, classification and Hessian bounds prove the theorem.
The main difficulty is making the three-point bound accurate enough to force
the candidate's seven inner-product intervals.

F\"oppl's list of stable arrangements includes
$10=1+4+4+1$~\cite[p.~190]{foppl}.
Yudin's simplex and cross-polytope optima and Andreev's icosahedron
are credited by Cohn and Kumar~\cite[Section~1]{cohnkumar}; see also
\cite{yudin,andreev}. Cohn and Kumar's universal-optimality result is
Theorem~1.2 and Table~1 of~\cite{cohnkumar}.
Schwartz proved the five-point case~\cite[Theorem~1.1]{schwartz}.
For numerical data, see Erber and Hockney~\cite[Fermilab preprint, Table~1]{erber}
and Wales and Ulker~\cite{cambridge}.

Bachoc and Vallentin~\cite[Section~1]{bachoc} credit the linear programming method to
Delsarte, Goethals and Seidel~\cite{delsarte}. Cohn and
Woo~\cite[Section~1.1]{cohnwoo} credit its first energy-minimization application to Yudin~\cite{yudin}.
Our three-point bound uses Bachoc and Vallentin~\cite[Corollary~3.5]{bachoc}
and Cohn and Woo~\cite[Theorem~5]{cohnwoo}.

Tran proves optimality and uniqueness of the pentagonal bipyramid for
seven charges~\cite{n7}. Kryvonos, Liehr and Taylor prove optimality and
uniqueness of the eight-point square antiprism~\cite[Theorem~1.1]{n8}.
Tooby-Smith and Zughaid give a separate, ongoing Lean development
for eight charges~\cite{n8warrant}.
Zarco gives exact three-point certificates for the five-point Riesz
energies with exponents one through six and Lean developments for exponents
one and two~\cite{zarco5}. Zarco's seven-point project treats uniqueness
of the pentagonal bipyramid for logarithmic and inverse-square energies;
its Coulomb argument uses Tran's local lemma~\cite{zarco7}.
Concurrent ten-point Lean work by \texttt{saberwatchmanga} (formerly
\texttt{terry2418}) includes the October 7 local-minimum
proof in the full space of ten unit-sphere points~\cite{concurrent,concurrentlocal}.
The cutoff $32.717$ also appears in~\cite{concurrentchord}, which proves
that energy at most this value forces a pair farther apart than $1.935$.

Jingxing Huang also reports a separate nine-point Lean proof candidate, with
conditional independent Python checking~\cite[README and manuscript abstract]{huangn9}.
Xie's preprint, posted on November 2, 2026, eleven days after the first
version of this work (October 22, 2026)~\cite{v1}, independently proves
optimality and uniqueness for nine and ten charges~\cite[Theorem~1.1]{xie},
using three-point energy bounds, Gram classification and a Hessian bound
with exact and interval arithmetic.

This work is checked in Lean from the definitions (Section~\ref{sec:verification}).

\begin{figure}[htbp]
\centering
\includegraphics[width=.70\linewidth]{antiprism.pdf}
\caption{The bicapped square antiprism, viewed from the side and from above.
The labels identify the points in Section~\ref{app:candidate}.}
\label{fig:antiprism}
\end{figure}

\section{Proof of the main theorem}
Optimizing its height alone would not exclude asymmetric competitors.
The three-point bound forces pairwise inner products into short intervals;
Gram-determinant tests determine their assignment to pairs,
and orthogonal alignment brings the competitor into the region where a
positive second variation and an explicit remainder bound apply.

\subsection{The bicapped square antiprism}\label{app:candidate}
We define the candidate and isolate its height.
For $0<h<1$, write $r=\sqrt{1-h^2}$ and $q=r/\sqrt2$. Define $p(h)$ by
\begin{align*}
 p_0&=(0,0,1),&p_1&=(0,0,-1),\\
 p_2&=(r,0,h),&p_3&=(0,r,h),&p_4&=(-r,0,h),&p_5&=(0,-r,h),\\
 p_6&=(q,q,-h),&p_7&=(-q,q,-h),&p_8&=(-q,-q,-h),&p_9&=(q,-q,-h).
\end{align*}

These coordinates are preserved by rotation through $\pi/4$ about the
polar axis followed by reflection in the equatorial plane, and by
reflection in the vertical plane through $p_2$ and the poles. The
16-element group generated by these maps is conventionally denoted
$D_{4d}$.

The derivative $S$ is continuous and strictly increasing on $[a,b]$,
and its endpoint signs satisfy $S(a)<0<S(b)$. The intermediate value
theorem and strict monotonicity therefore give a unique zero in this
interval. Define $h_*$ by $S(h_*)=0$ and $h_*\in[a,b]$.
An admissible configuration is an injective map to $S^2$.
The coordinate verification is in Appendix~\ref{app:energydata}.

The seven distinct inner products of the candidate are
\[
 -1,\quad h_*,\quad-h_*,\quad h_*^2,\quad2h_*^2-1,\quad
 \frac{1-h_*^2}{\sqrt2}-h_*^2,\quad
 -\frac{1-h_*^2}{\sqrt2}-h_*^2.
\]
\subsection{From energy bounds to a common interval pattern}\label{sec:global}
We now show that every admissible competitor of energy at most the
candidate's has nearly the same matrix of pairwise inner products, after
relabeling. Let $f(t)=(2-2t)^{-1/2}$. For unit vectors, the pair energy is
$f(\langle x_i,x_j\rangle)$. Throughout this section, $p=p(h_*)$ and
$x$ is an arbitrary admissible configuration satisfying $\E(x)\leq\E(p)$.

We bound the energy lost by replacing the pair potential with a polynomial;
this loss will force every pair into one of seven short intervals.
\paragraph{Separation of points.}
For a competitor of energy at most $\E(p)$, a two-point bound first gives
$\langle x_i,x_j\rangle<13/20$ for distinct indices.
The polynomial verification is given in Appendix~\ref{app:separation}.

\paragraph{Three-point bound.}
The next bound uses a fixed rational polynomial and a finite set of
rational matrices; together these data form the \emph{three-point
certificate}. Define
$m(t)=\sum_{j=0}^{16}c_jt^j-2^{-130}$, where the coefficients $c_j$ are the \href{https://github.com/6/clank-lab/tree/e987408cf2d4c27c6e0c10d9f1a522ce3156c632/results/thomson-10}{rational data in the supplement}~\cite{supplement}. The downward
shift ensures that $m$ lies below $f$ throughout $[-1,13/20]$.
Let $U$ be the fixed rational upper bound in the certificate.

For three unit vectors $x_i,x_j,x_k$, use the argument convention
$u=\langle x_i,x_j\rangle$, $v=\langle x_i,x_k\rangle$ and
$t=\langle x_j,x_k\rangle$. The matrices specify two polynomials $K$
and $W$. The data and kernel polynomials are defined in
Appendices~\ref{app:kernels} and~\ref{app:certificates}. Define the residual polynomial $\mathcal R$ by
\[
 \frac{m(u)+m(v)+m(t)}3-\frac{U-45\cdot2^{-130}}{45}
   =K(u,v,t)+W(u,v,t)+\mathcal R(u,v,t).
\]

Here $\|\mathcal R\|_1$ is the sum of the absolute values of the residual's
rational coefficients.

First, the sum of $K$ over
all ordered triples of distinct indices is nonnegative for every
configuration of ten unit vectors.

Define polynomials $C_n(\alpha,\beta)$ by
\[
 C_0=1,\qquad C_1=\alpha,\qquad
 C_{n+2}=2\alpha C_{n+1}-\beta C_n,
 \qquad T_k(u,v,t)=C_k(t-uv,(1-u^2)(1-v^2)).
\]
Here $u$ and $v$ are the inner products with the first, distinguished
point, and $t$ is the inner product of the other two points.
Fixing that
first point and projecting the others onto its perpendicular plane
identifies the projected vectors with complex numbers. The
recurrence expresses real parts of their powers. Therefore the quadratic sums of $T_k$, with weights given by products
of real point weights, are squared absolute values of complex sums and
are nonnegative.
This is the spherical three-point positivity used in the proof.

For exact prior statements see Bachoc--Vallentin~\cite[Corollary~3.5]{bachoc}
and Cohn--Woo~\cite[Theorem~5]{cohnwoo}. The
repeated-index corrections are defined in Appendix~\ref{app:kernels}.
Second, $W$ is a sum of weighted polynomial squares, and is nonnegative
on the Gram domain defined by
$u,v,t\in[-1,13/20]$, $1+2uvt-u^2-v^2-t^2\geq0$.
The six weights are listed in Appendix~\ref{app:certificates}.
The residual estimate is given there as well.
Every residual monomial has absolute value at most one on this domain,
so this coefficient sum bounds the residual pointwise.
Put $L=45(2^{-130}+\|\mathcal R\|_1)$.

\begin{lemma}[Certified energy bound]\label{lem:threepoint}
For the fixed polynomial $m$ and constants $U,L$ just specified, every
configuration of ten unit vectors with
$\langle x_i,x_j\rangle\leq13/20$ for all $i\ne j$ satisfies
\[
 \E(p)\leq U\leq32717/1000,\qquad
 U-L\leq\sum_{i<j}m(\langle x_i,x_j\rangle),\qquad L<10^{-30}.
\]
\end{lemma}

Averaging the residual identity over the $10\cdot9\cdot8$ ordered
triples of distinct indices turns its pair term into
$\sum_{i<j}m(\langle x_i,x_j\rangle)/45$. This is because each of
the 45 unordered pairs occurs equally often in the three positions.
The polynomial shift $2^{-130}$ is included in $m$, so the reference
constant is $(U-45\cdot2^{-130})/45$. Bounding the averaged residual
by $\|\mathcal R\|_1$ and multiplying by 45 gives $U-L$.

For each pair, call the nonnegative difference between its true energy
and its polynomial lower bound its \emph{slack}. Their total is at most
$L$, because the energy is at most that of the candidate:
\[
 \sum_{i<j}(f-m)(\langle x_i,x_j\rangle)
 =\E(x)-\sum_{i<j}m(\langle x_i,x_j\rangle)
 \leq\E(p)-(U-L)\leq L.
\]
\paragraph{Localization of inner products.}
A \emph{window} is an open interval of radius $\delta=10^{-10}$ centered
at one of the seven candidate inner products in Section~\ref{app:candidate}. The slack satisfies $f(t)-m(t)\geq10^{-30}$
for every $t\in[-1,13/20]$ outside all seven windows. Since $L<10^{-30}$,
even one pair outside the windows would exceed the total available
slack. Every pair therefore belongs to a window.

\subsubsection{Classification of inner-product assignments}
We now classify which assignments of these seven windows to the pairs
can arise from ten unit vectors in three dimensions.
Number the seven candidate inner products by the colors zero through
six, as in the table in Appendix~\ref{app:classification}. Assign a color to each pair
according to the window containing its inner product.  The windows are
disjoint, so each pair has just one color.

An \emph{anchor triple} consists of three points whose three-by-three
Gram matrix has determinant greater than $1/100000$. Such a triple is
linearly independent.
For each sorted triple of pair colors, evaluate
the three-by-three Gram determinant over rational outer enclosures of
the three windows. The resulting \emph{determinant interval} contains
every determinant that those colors can realize. An anchor \emph{type}
is a sorted triple of pair colors. A type is
\emph{eligible} when this interval's upper endpoint is greater than the
threshold; every actual anchor triple has an eligible type.

The determinant intervals show that a
triangle with determinant at most the threshold can have only a color
permutation of $(0,1,2)$, $(1,1,4)$ or $(2,2,4)$. Each such triangle has
exactly one edge of color zero or four. If every triangle among the
five configuration points with indices zero through four had one of
these types, counting these marked edges over the ten triangles would
give ten. But each edge belongs to three triangles, so the same count
must be divisible by three. This contradiction supplies an anchor triple.
Each of the remaining seven points determines a \emph{node}: the three
colors of its pairs with the three anchor points. The four-by-four Gram
determinant of this point and the anchor points vanishes because four
vectors lie in three dimensions; interval evaluation removes nodes for
which this is impossible.

For two remaining points, form a four-by-four matrix with rows indexed
by the three anchor points followed by the first point, and columns
indexed by the same three anchor points followed by the second point.
Each entry is the inner product of its row-index and column-index vectors.
This matrix has rank at most three, so its
determinant vanishes. Two nodes are \emph{compatible} with a proposed
color between them when interval evaluation of this determinant contains
zero. The nodes specify the windows for inner products with the anchor points,
and the proposed color specifies the window for the one remaining entry.

Two nodes are adjacent when at least one color survives the compatibility condition, retaining
the list of all surviving colors on that edge. A \emph{clique} is a set
of seven nodes with an edge between every two. The seven remaining
points of an actual configuration give such a clique. They give distinct
nodes because the compatibility condition excludes all seven colors when the two node
indices are equal; that test still allows the two points' inner products
with the anchors to vary independently within the same windows.

The enumeration checks every clique in every eligible anchor type.
For each clique, its witness is a bijection from the three anchor points
and seven nodes to the candidate's ten indices. The witness preserves
the anchor and node colors and checks \emph{every surviving color} on
each clique edge against the candidate color. Thus no separate choice
of edge colors is needed: all colors that an actual configuration could
use are forced to agree with the same candidate labeling.

\paragraph{Classification.}
The finite classification proves that there exists a permutation
$\tau$ for which
\begin{equation}
 |\langle x_{\tau(i)},x_{\tau(j)}\rangle
       -\langle p_i,p_j\rangle|\leq\delta
 \quad\text{for all }i,j.\label{eq:gram}
\end{equation}
Thus each pair has been assigned the same window as the corresponding
candidate pair. The permutation $\tau$ labels the competitor by the candidate indices.
\subsection{Alignment and strict local minimality}\label{sec:local}
This section proves that a competitor of no greater energy satisfying
\eqref{eq:gram} is congruent to the candidate. We first align it with the
candidate and then show that any remaining displacement raises energy.

\subsubsection{From inner products to point displacements}
 Among orthogonal maps, choose $Q$ minimizing the sum of
squared displacements from $p$, and put
\[
 y_i=Qx_{\tau(i)},\qquad \eta_i=y_i-p_i,\qquad
 \rho^2=\sum_i\|\eta_i\|^2.
\]
Write $\eta\in\R^{30}$ for the concatenation of the ten displacement
vectors $\eta_i$. The quantity $\rho$ is their total displacement.
A quantitative Gram-stability argument turns~\eqref{eq:gram} into an
orthogonal alignment. It uses the candidate anchor points $p_2,p_3,p_6$:
the absolute values of the inner products of pairs $(2,3)$, $(2,6)$ and $(3,6)$ are at
most $19/100$, $41/100$ and $41/100$, respectively. The corresponding
pairs of relabeled competitor anchor points consequently satisfy the absolute
inner-product bounds $1/5,5/12,5/12$. In Gram--Schmidt, each residual
is the component of an anchor point orthogonal to the span of the
preceding anchor points. The lengths of the two residuals are at least
$2/3$ and $1/2$. Thus the divisions used to recover coordinates from
inner products have denominators bounded away from zero.

In the resulting orthonormal frames, the coordinate differences for each
point are at most $\delta$, $22\delta$ and $646\delta$, respectively.
These scalar estimates follow by applying the product, square-root and
quotient difference bounds to the Gram--Schmidt formulas; they are
proved by scalar perturbation estimates with rational constants. Relaxing each to
$650\delta$ and summing the 30 coordinate squares gives
$\rho^2\leq30(650\delta)^2\leq(10000\delta)^2$ for the constructed
alignment. Minimality transfers this bound to the minimizing alignment.
Thus
\[
 \rho\leq10000\delta=10^{-6}.
\]

Minimality of this orthogonal Procrustes alignment---least squares over
orthogonal maps---also gives the skew conditions below. Here $k,l$ index
the three coordinates, and $\eta_{i,k}$ is coordinate $k$ of the
displacement $\eta_i$:
\begin{equation}
 \sum_i (\eta_{i,k}p_{i,l}-\eta_{i,l}p_{i,k})=0
 \quad(k,l\in\{1,2,3\}).\label{eq:skew}
\end{equation}
These equations make the displacement orthogonal to infinitesimal
rotations. Each displacement
also has the radial component
$\langle p_i,\eta_i\rangle=-\|\eta_i\|^2/2$, by the exact unit-sphere identity.
Thus the displacement itself need not lie in the tangent plane.
\subsubsection{Stationarity and the full second variation}
We establish stationarity and a positive quadratic bound for every
perturbation after removing infinitesimal rotations.
The candidate is stationary with respect to arbitrary tangent motions
of all ten points. Write $\nabla_i$ for the gradient with respect to the
three coordinates of point $i$. Since the energy is invariant under
orthogonal maps and relabeling, its gradient transforms under the
candidate's symmetries in the same way as the points do. A quarter-turn
fixes each pole, so its gradient is vertical. The reflection in the
vertical plane through $p_2$ fixes $p_2$, so its gradient lies in that
plane. After removing the radial direction, the only possible gradient
component there is along the motion of $p_2$ as the height changes.

All eight square points form one orbit under the fixed $D_{4d}$ group,
and changing height respects these same symmetries. Their contributions
to the height derivative are therefore equal; the poles do not move.
Thus $S(h_*)$ is eight times the contribution of $p_2$. Its vanishing
makes that tangential component zero, and symmetry does the same at all
eight square points. Every gradient is consequently radial.

More precisely,
$\nabla_i\E(p)=\lambda_i p_i$, where
$\lambda_i=-\tfrac12\sum_{j\ne i}\|p_i-p_j\|^{-1}$.
We call $\lambda_i$ the radial coefficient; it is the spherical Lagrange
multiplier.

Let $H(h)$ be the $30\times30$ matrix at $p(h)$ defined by the following
blocks, and abbreviate $H=H(h_*)$. At the stationary candidate it is
the constrained second variation.
In the block formula at a general height,
the radial coefficient means
$\lambda_i(h)=-\tfrac12\sum_{j\ne i}\|p_i(h)-p_j(h)\|^{-1}$;
stationarity is asserted only at $h_*$.
For a nonzero pair-difference vector $d$, the pair
Hessian is
\[
 B(d)=\frac{3dd^{\mathsf T}}{\|d\|^5}
           -\frac{I_3}{\|d\|^3},
\]
where the off-diagonal block of $H$ for two different point indices is the
negative of $B(p_i-p_j)$. The diagonal block at point $i$ is the sum of
$B(p_i-p_j)$ over the other nine points, minus the radial coefficient at
that point times the three-by-three identity. These blocks specify the sphere-constrained second variation, including
the radial correction.

Similarly, let $R(h)$ have as its three columns the standard
coordinate-axis infinitesimal rotations of $p(h)$, each with unit angular
speed, and abbreviate $R=R(h_*)$.

\paragraph{Matrix bound.}
The exact matrix bound is
\begin{equation}
 H+RR^{\mathsf T}-\frac1{20}I_{30}\succeq0.\label{eq:psd}
\end{equation}
Rational interval arithmetic verifies the same inequality with $H(h)$
and $R(h)$ throughout $[a,b]$, hence at $h_*$.
An invertible change of basis, applied by congruence to the matrix on
the left of~\eqref{eq:psd}, transforms it into one with
strictly positive diagonal entries, each greater than the sum of the
absolute values of the other entries in its row. This strict diagonal
dominance proves positive definiteness; the inverse change of basis
gives~\eqref{eq:psd}. Appendix~\ref{app:local} gives the
matrix calculation.
For the concatenated displacement $\eta$, equation~\eqref{eq:skew} gives
$R^{\mathsf T}\eta=0$, and~\eqref{eq:psd} implies
$\eta^{\mathsf T}H\eta\geq\rho^2/20$. The alignment allows all orthogonal
maps; $R$ removes their continuous rotation directions. The estimate
covers every nearby point of $(S^2)^{10}$ after orthogonal alignment,
including perturbations that break $D_{4d}$ symmetry.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:mainproof}
Section~\ref{app:candidate} and Appendix~\ref{app:energydata} establish the candidate.
Lemma~\ref{lem:threepoint}, the checked classification~\eqref{eq:gram} and alignment
reduce competitors of no greater energy to the local estimate.
Since $10^{-6}\leq1/1000$, its radius hypothesis is satisfied.
We use~\eqref{eq:psd} and the following remainder bound.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For a nonzero pair-difference vector $d$ and its
perturbation $w$, put $\ell=\|d\|>0$.

\paragraph{Pair remainder bound.}
For $\|w\|\leq \ell/200$, the algebraic pair estimate is
\begin{align}
 \frac1{\|d+w\|}\geq{}&\frac1\ell-\frac{\langle d,w\rangle}{\ell^3}
 +\frac{3\langle d,w\rangle^2-\ell^2\|w\|^2}{2\ell^5}
 -\frac{51}{50}\frac{\|w\|^3}{\ell^4}.\label{eq:remainder}
\end{align}
The summed remainder estimate is given in Appendix~\ref{app:localdetails}.
The linear terms also have a quadratic expression on the sphere.
By radial stationarity, their sum is the sum, over points, of the radial
coefficient times $\langle p_i,\eta_i\rangle$. The exact sphere identity
$\langle p_i,\eta_i\rangle=-\|\eta_i\|^2/2$ makes this minus one half of the
sum of the radial coefficients times the squared displacements. Adding
the quadratic terms from the pair Hessians therefore gives one half of
the constrained quadratic form $\eta^{\mathsf T}H\eta$: the radial correction
is exactly the one subtracted in the diagonal blocks of $H$.
Consequently, throughout $\rho\leq1/1000$, one obtains
\[
 \E(y)-\E(p)
 \ \geq\ \frac12 \eta^{\mathsf T}H\eta-\frac{153}{10}\rho^3
 \ \geq\ \frac{\rho^2}{40}-\frac{153}{10}\rho^3
 \ \geq\ \frac{\rho^2}{200}.
\]
For every nonzero aligned displacement with $\rho\leq1/1000$, the final
quantity is positive. Since $\E(y)=\E(x)\leq\E(p)$, the inequality forces
$\rho=0$, hence $y=p$ exactly. Every competitor of energy at most
$\E(p)$ is therefore congruent to $p$; all remaining competitors have
strictly larger energy. Conversely, orthogonal transformations and
permutations preserve energy. This proves both optimality and the
equality case in Theorem~\ref{thm:main}. The candidate itself attains the
minimum.

\end{proof}

\section{Formal verification}\label{sec:verification}
Theorem~\ref{thm:main} and its proof are formalized in Lean. The theorem
\nolinkurl{ThomsonN10.thomson_ten_complete} states:
\begin{quote}
Exactly one real height $h\in[a,b]$ satisfies $S(h)=0$. For every such
height and every injective map $x:\{0,\ldots,9\}\to S^2$,
$\E(p(h))\leq\E(x)$, with equality if and only if $x$ is congruent to $p(h)$.
\end{quote}
The interval, stationarity equation and candidate coordinates are the
ones defined above. The formal hypotheses are unit
norm and injectivity; the energy is the same unordered-pair sum, and
orthogonal congruence includes reflections. The candidate's unit norms
and distinctness are also proved in Lean. The
\href{https://github.com/6/clank-lab/blob/thomson-10-v6/results/thomson-10/checks/README.md}{checking notes}
give the definitions and standard logical axioms, and distinguish the
supplementary numerical illustrations from the formal proof.

\clearpage
\begin{appendices}
\section{Candidate energy and interval data}\label{app:energydata}
We verify admissibility and evaluate the candidate energy.
The candidate is admissible: in the coordinates above, unit norm follows
from $r^2=1-h_*^2$ and $2q^2=r^2$. The two poles and the two squares
have distinct heights; within each square the four planar coordinates
are distinct because $r,q>0$. Thus the ten points are distinct.

The 45 unordered pairs consist of one pole pair, eight neighboring and
four opposite pairs within the squares, two classes of eight pairs
between the squares, and sixteen pole--square pairs. Grouping them gives
\begin{align}
 F(h)={}&\frac12+\frac{4\sqrt2+2}{\sqrt{1-h^2}}
 +\frac8{\sqrt{2-\sqrt2+(2+\sqrt2)h^2}}
 +\frac8{\sqrt{2+\sqrt2+(2-\sqrt2)h^2}}\nonumber\\
 &+\frac8{\sqrt{2-2h}}+\frac8{\sqrt{2+2h}}.\label{eq:energy}
\end{align}
The terms appear in that order: pole pair, pairs within the squares,
the two between-square classes, and the two pole--square classes.
Write $S(h)=F'(h)$ for the derivative of this energy with respect to
height. Its explicit formula is given in Appendix~\ref{app:interval}.
Let $[a,b]$ be the exact rational interval defined in
Appendix~\ref{app:interval}. It satisfies $0<a<b<1$ and
$b-a=1/(2D)<2^{-300}$, where the integer denominator $D$ is given there.
For orientation, this narrow interval lies inside
\[ [0.42268742404398,0.42268742404400]. \]
Its decimal begins $0.422687424043986\ldots$. The root existence and
uniqueness in this interval are proved in Lean.

\section{Finite classification of interval assignments}\label{app:classification}
The table records the candidate's distance classes.
An anchor triple must exist.
For example, the candidate's pole
pair receives the color of the window centered at $-1$.
The nine
witnesses correspond to nine enumerated node subsets with their anchor
types; all give the same candidate pattern up to relabeling.
\begin{center}
\begin{tabular}{ccl}
Color & Candidate inner product & Number of pairs\\ \hline
0 & $-1$ & 1\\
1 & $h_*$ & 8\\
2 & $-h_*$ & 8\\
3 & $h_*^2$ & 8\\
4 & $2h_*^2-1$ & 4\\
5 & $(1-h_*^2)/\sqrt2-h_*^2$ & 8\\
6 & $-(1-h_*^2)/\sqrt2-h_*^2$ & 8
\end{tabular}
\end{center}

The subsequent enumeration treats all 43 eligible anchor types.
Reorder the three anchor points so that the colors of their pairs
(first, second), (first, third), (second, third) are nondecreasing.
Permuting three vertices permits every permutation of their three edges,
so such an order always exists. The node coordinates in Section~\ref{sec:global} use this
fixed order. For example, the candidate triple $p_2,p_3,p_6$ has ordered
pair colors $(3,5,5)$.

The classification is proved in Lean; \href{https://github.com/6/clank-lab/blob/thomson-10-v6/results/thomson-10/checks/README.md}{the checking notes} identify its
certificate and formal soundness statement.

\section{Remainder estimates}\label{app:localdetails}
The following estimates supply the pair bounds used in Section~\ref{sec:mainproof}.
\subsection{Pair remainder and summed error}
For this second-order Taylor bound with cubic error, put
$z=(2\langle d,w\rangle+\|w\|^2)/\ell^2$.
The proof bounds $(1+z)^{-1/2}$ below by
$1-z/2+3z^2/8-5z^3/16$ on $-1<z\leq1$, then applies this bound to the
normalized pair displacement.
Every candidate pair distance is at least one. For $d=p_i-p_j$,
$w=\eta_i-\eta_j$, the geometric bounds are
\[
 \|\eta_i-\eta_j\|\leq\tfrac32\rho,\qquad
 \sum_{i<j}\|\eta_i-\eta_j\|^3\leq15\rho^3.
\]
The first follows from $\|\eta_i-\eta_j\|\leq\sqrt2\rho\leq
\tfrac32\rho$. For the second, the identity for the sum of squared
pair differences gives $\sum_{i<j}\|\eta_i-\eta_j\|^2\leq10\rho^2$.
Multiplying this by the largest pair displacement gives the cubic bound.
For $\rho\leq1/1000$, these satisfy the hypothesis of~\eqref{eq:remainder}.
Summing the error over all 45 pairs bounds it by
$(51/50)15\rho^3=(153/10)\rho^3$.

\section{Certificate data}\label{app:formal}
The following data give the rational bounds used in the proof.

\subsection{The exact height interval}\label{app:interval}
We define the rational interval and stationarity equation.
For the rational height interval used in Section~\ref{sec:candidate},
let $A$ and $D$ be the integers defined below, with $D$ the denominator.
Its endpoints $a,b$ are defined by
\[
 a=A/D,\qquad b=(2A+1)/(2D),
\]
{\scriptsize
\begin{align*}
 A&=513213568640798381215999065069135718731748351905698829816800875926548421101580455514066781,\\
 D&=2^{283}\cdot5^7.
\end{align*}
}
For the explicit stationarity equation, set
\[
 u_-(h)=2-\sqrt2+(2+\sqrt2)h^2,\qquad
 u_+(h)=2+\sqrt2+(2-\sqrt2)h^2.
\]
The derivative of the family energy is
\begin{align}
 S(h)={}&\frac{(4\sqrt2+2)h}{(1-h^2)\sqrt{1-h^2}}
 -\frac{8(2+\sqrt2)h}{u_-(h)\sqrt{u_-(h)}}
 -\frac{8(2-\sqrt2)h}{u_+(h)\sqrt{u_+(h)}}\nonumber\\
 &+\frac8{(2-2h)\sqrt{2-2h}}-\frac8{(2+2h)\sqrt{2+2h}}=F'(h).
 \label{eq:stationarity}
\end{align}

\subsection{The separation polynomial}\label{app:separation}
\paragraph{Separation of points.}
Rational interval evaluation gives $\E(p)\leq32717/1000$
(Appendix~\ref{app:certificates}), so this is also an energy cap for
the competitor.
Let $g$ be the quartic polynomial defined below. It lies below $f$ on the whole interval
$[-1,1)$ and has nonnegative coefficients in the Legendre basis.
The spherical-harmonic addition identity therefore expresses the sum of
$g(\langle x_i,x_j\rangle)$ over all ordered pairs, including the
diagonal, as a constant plus nonnegative weighted squares. Each square
is the square of the sum, over the ten points, of a fixed spherical
harmonic of degree one through four. Subtracting the diagonal contribution
and dividing by two gives a lower bound of
$13111005315721/401353681050>32.666$ for the sum over unordered distinct pairs.
If any pair had inner product at least $13/20$, its energy minus $g$
would exceed $51/1000$. All other pair differences are nonnegative.
Adding $51/1000$ to the exact polynomial lower bound exceeds
$32717/1000$ by more than $0.00096$, a contradiction. Thus $\langle x_i,x_j\rangle<13/20$ for every $i\ne j$.

This records the quartic used to exclude too-close pairs before applying
the three-point bound. Write $P_k$ for the Legendre polynomial of degree
$k$, normalized by $P_k(1)=1$. The polynomial is
\begin{align*}
 g(t)={}&\frac{17\,366\,680\,031}{21\,123\,877\,950}
 +\frac{833\,419\,493\,024}{1\,672\,307\,004\,375}P_1(t)
 +\frac{1\,760\,733\,078\,976}{7\,023\,689\,418\,375}P_2(t)\\
 &+\frac{17\,766\,191\,104}{185\,811\,889\,375}P_3(t)
 +\frac{5\,504\,237\,568}{260\,136\,645\,125}P_4(t).
\end{align*}
The nonnegative coefficients give the spherical-harmonic sum identity.
The inequalities $g(t)\leq f(t)$ on $[-1,1)$ and
$f(t)-g(t)>51/1000$ on $[13/20,1)$ follow from exact polynomial
identities with nonnegative Bernstein coefficients.

\subsection{The three-point kernel polynomials}\label{app:kernels}
The kernel $K$ has a nonnegative sum over triples, as follows.

For block $k$, let $J^{(k)}$ be its supplied factor matrix (the integer
entries divided by $2^{200}$, with unused entries set to zero in an
eleven-by-eleven matrix).
Its column polynomials and the polynomial with this distinguished first
point are
\[
 \phi_{kr}(u)=\sum_{i=0}^{10}J^{(k)}_{ir}u^i,\qquad
 \mathcal A_k(u,v,t)=\sum_{r=0}^{10}\phi_{kr}(u)\phi_{kr}(v)T_k(u,v,t).
\]
Let $\overline{\mathcal A}_k$ be the average of $\mathcal A_k$ over all six permutations
of its three arguments. The repeated-index correction and full kernel
are
\begin{align*}
 K_k(u,v,t)={}&8\overline{\mathcal A}_k(u,v,t)+\overline{\mathcal A}_k(u,u,1)
 +\overline{\mathcal A}_k(v,v,1)+\overline{\mathcal A}_k(t,t,1)
 +\tfrac19\overline{\mathcal A}_k(1,1,1),\\
 K(u,v,t)={}&\sum_{k=0}^{9}K_k(u,v,t).
\end{align*}
The coefficients account for repeated indices in the full triple sum.
There are $10\cdot9\cdot8=720$ ordered triples with distinct indices,
$10\cdot9=90$ for each of the three ways exactly two indices coincide,
and ten with all indices equal. Divide the full sum by 90: the distinct
triple average has coefficient $720/90=8$, each repeated-pair average
has coefficient one, and the constant has coefficient $10/90=1/9$.
Averaging $K_k$ over distinct triples gives exactly this normalized full
sum. Its nonnegativity therefore gives the required distinct-triple
positivity of $K$.

\subsection{The three-point certificate}\label{app:certificates}
We record the exact certificate bounds.
Interval
evaluation of the candidate gives $\E(p)\leq U$, where\newline
$U\approx32.71694946014758815455705751969994$.
Its exact value is given below.

The sum $\|\mathcal R\|_1$ of the absolute values of the residual's
rational coefficients is tiny:
$\|\mathcal R\|_1\approx1.1673222012517146\cdot10^{-56}$.

Put $L=45(2^{-130}+\|\mathcal R\|_1)$; numerically,
$L\approx3.306077861687684\cdot10^{-38}<10^{-30}$.
Averaging the defining identity over distinct triples
and using the two positivity properties gives Lemma~\ref{lem:threepoint}.

The candidate inequality in Lemma~\ref{lem:threepoint} is the separately established
interval bound above. For the pair-sum inequality, the unit-vector
hypotheses put every triple in the Gram domain, while the pair cap gives
$u,v,t\leq13/20$, where all weights of $W$ are nonnegative.
The triple-to-pair averaging in Section~\ref{sec:global} explains the factor 45 in $L$. The much weaker separation bound used
Delsarte--Yudin linear programming~\cite[Section~1]{bachoc}~\cite[Section~1.1]{cohnwoo}; here the error is small enough to
force every pair into a candidate window.

The following rational data and weights give Lemma~\ref{lem:threepoint}.
The polynomial coefficients are the fixed rational data in the
certificate \texttt{data/certificate.json.gz} of the published
development (linked below the title). Its candidate-energy bound is the exact rational
\begin{center}\small
$U=\dfrac{52\,574\,110\,779\,609\,793\,015\,977\,559\,478\,279\,245\,057\,879\,406\,410\,836\,764\,596\,571\,436}{2^{200}}$.
\end{center}
Write $\Delta=1+2uvt-u^2-v^2-t^2$ for the Gram determinant. Before
averaging over permutations of $u,v,t$, the six weights multiplying
polynomial squares are
$1$, $1+u$, $13/20-u$, $\Delta$, $(1+u)(13/20-u)$ and
$\Delta(1+u)(13/20-u)$. Each is used for two blocks, one symmetric and
one antisymmetric under interchange of $v,t$; after squaring and
permutation averaging all twelve blocks are nonnegative on the same
Gram domain.

\paragraph{Scalar inequalities.}
The minorant and the slack bound outside the windows are certified by
subdividing rational intervals and checking nonnegative Bernstein
coefficients of integer polynomials. The substitution
$t=1-2y^2$, with $y=\sqrt{(1-t)/2}>0$, turns the reciprocal-square-root
inequalities into polynomial inequalities after multiplication by positive
denominators.

\subsection{Interval matrix verification}\label{app:local}
The interval Hessian calculation encloses the arithmetic and square-root
operations over the full height interval. Its change-of-basis matrix is
upper triangular with all diagonal entries equal to one, hence invertible.
Interval bounds on the transformed matrix certify strict diagonal
dominance.

\end{appendices}
\clearpage
\begingroup\raggedright

\endgroup
\end{document}